\documentclass[runningheads,orivec]{llncs}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit,calc}
\usepackage{xurl}
\usepackage{etoolbox}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}

\AtEndEnvironment{proof}{\qed}

\providecommand{\llbracket}{[\![}
\providecommand{\rrbracket}{]\!]}
\newcommand{\F}{\mathbb F_2}

\newcommand{\sh}[1]{\llbracket #1\rrbracket}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\polylog}{\operatorname{polylog}}

\newcommand{\cU}{\mathcal U}
\newcommand{\cA}{\mathcal A}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\bits}{\{0,1\}}
\newcommand{\HH}{\mathsf H}
\newcommand{\PP}{\mathsf P}
\newcommand{\cost}{\mathsf{cost}}
\newcommand{\etal}{et al.\ }

\hypersetup{bookmarksdepth=2,pdftitle={Perfectly Secure Distributed ORAM in Linear Space},
            pdfauthor={Yuntian Chen, Tianpei Lu, Jingjuan Yu, and Yuxiang Luan}}

\begin{document}

\title{Perfectly Secure Distributed ORAM\texorpdfstring{\\}{ }in Linear Space}
\titlerunning{Perfectly Secure Distributed ORAM in Linear Space}

\author{Yuntian Chen\inst{1} \and
        Tianpei Lu\inst{2}\thanks{Corresponding author: Tianpei Lu (\email{lutianpei@zju.edu.cn}).} \and
        Jingjuan Yu\inst{3} \and
        Yuxiang Luan\inst{1}}
\authorrunning{Y. Chen et al.}
\institute{Northwest University, Xi'an, China\\
\email{chenyt\_x@163.com, luanyx@stumail.nwu.edu.cn}
\and Zhejiang University, Hangzhou, China\\
\email{lutianpei@zju.edu.cn}
\and Shanxi University, Taiyuan, China\\
\email{yujingjuan@sxu.edu.cn}}

\maketitle

\begin{abstract}
We study the total interparty communication of three-party distributed oblivious RAM (DORAM) with perfect security against a single static, semi-honest corruption. For an array of $N$ words of $d\ge L$ bits, let $L=\lceil\log_2 N\rceil$, $u=\lceil\log_2 L\rceil$, and $2^h$ be the fanout. We give a uniform, zero-error construction that uses $O(Nd)$ bits of total storage and initial communication, with amortized communication $O((d+L^2)L/h)$ bits per access. At $h=u$, local work is polynomial in $L$ per data bit, eliminating the exhaustive subset-verification setup of the perfect MetaDORAM protocol at its polylogarithmic fanout point.

Our directory separates a dense snapshot from a short dynamic log and uses two independent random permutations to hide whether a requested version resides in the snapshot or the log, compressing schedule storage to linear space. We extend the secret-shared private information retrieval (PIR) transformation to one-round two-server PIR with a general private decoder. Recursion charges uploads per node but answers and decoding per bit, allowing asymmetric budgets. We obtain $h=2^{\Omega(\sqrt{u})}$ with $N^{o(1)}$ work per access for polylogarithmic words. Finally, we prove an exact finite-horizon write count for immutable tables with free deletion and splitting, yielding a matching $\Omega((d+L^2)L/h)$ converse for a restricted class of separately charged recursive rebuilds.

\end{abstract}
\section{Introduction}
An oblivious RAM (ORAM) hides the sequence of memory locations accessed by a computation. With equal-width words and probes, a small client incurs logarithmic I/O overhead \cite{kl,ln}, even counting total probes across servers with one passive corruption \cite{lsy}. In distributed oblivious RAM (DORAM), parties compute locally on their memory shares while addresses, words, and outputs remain secret shared, so a single interparty message can summarize many local probes. We ask how many bits the parties must exchange per read-modify-write, including rebuilds, under perfect security.

Let $L=\lceil\log N\rceil$, $u=\lceil\log L\rceil$, $b=2^h$ and $\ell=1+\lceil L/h\rceil$. Falk, Noble, and Ostrovsky \cite{fnofull,fno} introduced MetaDORAM2, a three-party protocol achieving perfect security with amortized communication
\begin{equation}\label{eq:base}
 O\bigl(d\log_b N + bL + L^3/u\bigr)
\end{equation}
bits for a fanout parameter $b\ge 2$. For $d=\Theta(L^2)$ and $b=\Theta(L)$ this is $O(L/u)$ words per access. Uniform setup tests $\sum_{m=L+5}^N\binom{2N}{m}$ subsets for a successful hash family; size-dependent advice avoids this test \cite{fnofull,fno}.

\paragraph{An open question of MetaDORAM.}
Falk \etal ask for an explicit degree-$\Theta(L)$ expander from $2N$ labels to $\Theta(K)$ slots with at least $K$ neighbors per $K$-set \cite[Sec.~7]{fnofull}. We address the DORAM setup problem behind this question, not the stated degree bound. With private lookup, an $L^{O(1)}$-fold increase in candidates costs only $O(\log L)$ extra index bits. Thus explicit dispersers suffice without exhaustive verification.

\paragraph{Overview of contributions.}
\begin{enumerate}
\item \textbf{Linear-space directory.} By shortening each epoch to $\tau=n/F$ accesses with $F=\Theta(\ell)$ and pairing two independent random permutations, we compress the schedule and pad storage to $O(Nd)$ bits. The second permutation reveals one row index per access, assigning a fresh dummy row to snapshot hits so that snapshot versus log hits remain perfectly indistinguishable through epoch refresh.
\item \textbf{Replicated lookup with explicit placement.} We extend the secret-shared PIR transformation \cite[App.~A]{fnofull} to one-round two-server PIR with a general privately evaluated decoder. Recursion permits $q=O(L\ell)$ upload bits per node and $a=O(\ell)$ bits for answers and private decoding per retrieved bit. This accommodates explicit dispersers~\cite{teutsch}.
\item \textbf{Uniform synthesis for superpolylogarithmic fanout.} The cycle lift \cite{rag} gives A and B; a coefficient circuit gives B$^+$. For C and C$^+$ we turn existence of binary PIR designs into uniform response algorithms by public linear algebra. C$^+$ exploits the larger upload budget.
\item \textbf{Exact write count for immutable tables.} We prove an exact finite-horizon write distribution $B_R(t)$ for dynamization with $R$ immutable tables when obsolete deletion and splitting of surviving tables are free. Using a single bit-reversal address sequence that is injective within each epoch at every depth, we obtain a matching $\Omega((d+L^2)L/h)$ lower bound for separately charged recursive rebuilds.
\end{enumerate}

\paragraph{Cost convention.}
All logarithms are binary. Pad to $N=2^L$ and assume $L\le d\le N^{O(1)}$. We count all interparty bits, including sharing schedules and refreshes. Sharing a plaintext input costs a further $O(Nd)$ bits. Local work counts bit operations with $\poly(L)$ addressing cost; exact sampling from fair coins takes expected time.

\begin{theorem}[Main theorem]\label{thm:main}
In the three-party model of \cref{sec:model}, there is a perfectly secure online DORAM with total storage $O(Nd)$ bits whose total communication over any sequence of $T$ operations is bounded by
\begin{equation}\label{eq:main}
 O\left(Nd+T(d+L^2)\frac{L}{h}\right)
\end{equation}
bits. The five uniform instantiations listed in \cref{tab:results} hold for all sufficiently large $N$, with expected initial local work $Nd\,\poly(L)$ including public parameter generation and the stated amortized local work per data bit thereafter. A through B$^+$ use \cref{sec:elementary}; C and C$^+$ use the lowering property in \cref{sec:strong}.
\end{theorem}

\begin{table}[t]
\centering\footnotesize
\caption{Perfect three-party DORAM at $d=\Theta(L^2)$. MetaDORAM2 uses $b=\Theta(L)$. Work is expected; access costs are amortized after setup. Work/bit suppresses $\poly(L)$ factors. $\dagger$: our upper bound via augmenting paths (\cref{sec:cost}).}\label{tab:results}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Metric & MetaDORAM2 \cite{fnofull,fno} & This work (A--C$^+$) \\
\midrule
Storage (bits) & $\Theta(NdL/u)$ & $O(Nd)$ \\
Initial communication (bits) & $\Theta(NdL/u)$ & $O(Nd)$ \\
Uniform setup work & $2^{\Theta(N)}$ & $Nd\,\poly(L)$ \\
Communication (words/access) & $O(L/u)$ & $O(L/h)$ \\
Local work/access & $O(N\,\poly(L))^\dagger$ & $d\times$ the per-bit bound \\
Rounds/access & $\Theta(Lu)$ & $O(Lu)$ \\
Security model & \multicolumn{2}{c@{}}{Perfect; one static semi-honest corruption} \\
\midrule
Point & $h=\log b$ & Local work/bit \\
\midrule
A & $u$ & $1$ \\
B & $\Theta(u^2/\log u)$ & $2^{O(h)}$ \\
B$^+$, $0<c_1<\sqrt[3]{6}$ & $2^{\lfloor c_1 u^{1/3}\rfloor}$ & $2^{O(h)}$ \\
C, $0<c_2<1/2$ & $2^{\lfloor c_2\sqrt u\rfloor}$ & $2^{O(h)}$ \\
C$^+$, $0<c<1/\sqrt 3$ & $2^{\lfloor c\sqrt u\rfloor}$ & $2^{O(hu)}$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{corollary}[Word-width regimes]\label{cor:width}
Excluding initialization, the communication overhead per logical word is $O((1+L^2/d)L/h)$, which is $o(L)$ whenever $d=\omega(L^2/h)$. At $d=\Theta(L^2)$, instantiation B already improves the $O(L/u)$ upper bound of \eqref{eq:base} by a factor of $\Theta(u/\log u)$. Instantiations B, B$^+$, C, and C$^+$ have local work bounded by $N^{o(1)}$ whenever $d=\polylog(N)$.
\end{corollary}
\begin{proof}
Divide the second term of \eqref{eq:main} by $Td$. Even at the largest fanout in \cref{tab:results}, we have $hu = 2^{O(\sqrt{u})}u = o(L)$.
\end{proof}

For $d=\Theta(L)$ this is $O(L^2/h)$ words, not sublogarithmic. We do not improve all wide-word regimes either. See \cref{rem:concrete} for finite parameters.

\paragraph{Related work.}
Wider physical blocks can reduce ORAM transfer counts \cite{mega,ks}. Abraham \etal \cite{afnpr} prove lower bounds for a restricted set of PIR instructions. Multi-server ORAM with a trusted client trades local work for bandwidth \cite{km}, but privately simulating the client can add overhead. Here client state stays shared, and we charge preprocessing as well as online traffic, unlike the separate costs reported for Duoram \cite{duoram}.
\section{Security Model}\label{sec:model}
Three parties $\PP_0,\HH_1,\HH_2$ communicate over private point-to-point channels and hold independent random coins and local memory. At most one party is corrupted, statically and semi-honestly; the adversary observes that party's random tape, incoming messages, stored state, and local memory addresses. Public quantities are the array parameters, the number and boundaries of accesses, and the deterministic maintenance schedule. We call $\PP_0$ the \emph{builder} and $\HH_1,\HH_2$ the \emph{holders} \cite{fno}; these roles stay fixed across all recursive depths.

\paragraph{Ideal functionality.}
Given a shared array $V$, a shared address $x$, a write bit $a$, and a shared word $z$, an access returns a fresh sharing of $v=V[x]$ and updates $V[x]$ to $z$ if $a=1$ and to $v$ otherwise. Internal recursive calls execute a public linear-size circuit on $v$ and fresh shared arguments that returns the old word and replaces one component of a pair, avoiding a second recursive call on writes. The ideal functionality reveals no addresses, operation types, or array contents, and outputs fresh shares. We prove perfect security under sequential composition, where each logical request may depend on prior logical outputs. Active corruption, concurrency, and adaptive corruption are outside our scope.

\paragraph{Secret sharing.}
Write $\sh{x}$ for a secret sharing of $x$. We work in the standard passive honest-majority arithmetic/Boolean circuit hybrid \cite{bgw}, where private inputs, designated-party outputs, XOR-sharing conversions, fresh random bits, and Boolean gates each cost $O(1)$ bits per wire because the number of parties is constant. Concretely, degree-one Shamir sharing over $\mathbb{F}_4$ supports local multiplication followed by degree-reduction resharing at constant bit cost per gate. We distinguish between a \emph{two-holder sharing}, where $\HH_1$ and $\HH_2$ hold additive shares summing to the secret, and a \emph{replicated} value, where both holders store the exact same string.

\begin{lemma}[Private placement by permutation]\label{lem:route}
A designated party knowing an injection from $k$ inputs into $m$ slots can route shared $w$-bit strings to freshly shared outputs in $O(m(w+\log(2m)))$ communicated bits without revealing the injection.
\end{lemma}
\begin{proof}
Pad to $m$ inputs and extend the injection to a permutation $\pi$. Sample a uniform permutation $\pi_1$, set $\pi_2=\pi\pi_1^{-1}$, and send $\pi_j$ privately to the $j$th other party. In stage $j\in\{1,2\}$, convert the array to fresh additive shares between the designated party and party $j$, have both apply $\pi_j$ locally, and convert the resulting shares afresh before the next stage or output. A corrupted designated party knows both factors but sees a fresh random share at each conversion; any other corrupted party sees one uniform permutation and fresh shares. Sending two index permutations and converting a constant number of data arrays gives the claimed cost, following \cite[Appendix~B]{fnofull}.
\end{proof}

The XOR answers in \cite[App.~A]{fnofull} are already output shares. General two-server PIR \cite[Sec.~6.3]{fnofull} need not have this property; we charge separately for private decoding, including the inputs.
\begin{lemma}[Replicated lookup]\label{lem:pir}
Let $M=2^r$. Suppose a perfectly private, exact one-round two-server PIR on $M$ bits with database-independent queries reusable across columns has total upload at most $q$ bits, and that given the client's private state, the two answers for one bit can be privately decoded in $a$ communicated bits, including private input of the answers and decoding state. If both holders store the same array $Y$ of $M$ words of $w$ bits and $\sh{p}$ is a shared index, then computing a fresh sharing of $Y_p$ costs
\begin{equation}\label{eq:pir}
 O(r+q+wa)
\end{equation}
bits. When reconstruction is binary linear, $a$ can be taken linear in the combined answer length.
\end{lemma}
\begin{proof}
Sample $s\in\bits^r$ uniformly inside the circuit, open $s$ to both holders, and open $z=p\oplus s$ to the builder alone. Each holder locally defines $Y'_i=Y_{i\oplus s}$. The builder generates two PIR queries for index $z$ and sends one to each holder, reusing the same query pair across all $w$ bit columns. Both holders input their answers privately, the builder inputs its state $\sigma$, and the circuit evaluates $\mathsf{Dec}(\sigma,A_{1,j},A_{2,j})$ on the two answers for each column $j$, freshly sharing $Y'_z=Y_p$. For binary linear decoding, the circuit evaluates inner products with private coefficient vectors.

Conditioned on any $s$ and $Y$, each holder's single query has a distribution independent of $p$, and all column answers are local functions of that query, $s$, $Y$, and any independent answer coins. The builder observes a uniform $z$, its own query coins, and fresh output shares, and never sees either raw answer. These simulators are exact in the circuit hybrid even given prior state. The holder simulator draws a single query at index zero for all columns. Upload is paid once across all $w$ bits, whereas decoding scales linearly with $w$.
\end{proof}
\section{A Linear-Space Directory}\label{sec:compact}
We first establish an explicit deterministic placement rule and then build the recursive two-permutation directory around it.

\subsection{Explicit Deterministic Placement}\label{sec:placement}
Each dynamic table must place $K$ distinct labels drawn from a universe of size at most $2N$ into $O(K)$ slots so that the holders can enumerate a fixed candidate list of slots from a label and $K$ alone, while the builder knows the active labels and can determine which candidate slot was chosen without disclosing it.

\begin{lemma}[Deterministic placement]\label{lem:place}
For every public $K\le N$, there is a uniform placement algorithm using fewer than $4K$ slots and candidate list length at most $D(L)=L^{O(1)}$ that places every set of $K$ labels without collisions. Building a table takes $K\poly(L)$ local work, and enumerating the candidate list for a label takes $\poly(L)$ local work.
\end{lemma}
\begin{proof}
Apply the explicit disperser lemma attributed to Zimand in \cite[Section~4]{teutsch} over the universe of $(L+1)$-bit strings. For each $j$ from $\lfloor\log K\rfloor$ down to $0$, allocate a disjoint group of $2^{j+1}$ slots in which every set of at least $2^j$ labels has at least $2^j$ distinct neighbors; the degree and neighbor-enumeration time are polynomial in $L$, uniformly in $j$.

Process pending labels in a fixed order, placing each in its first unoccupied neighbor in group $j$ whenever one exists. Fewer than $2^{j+1}$ labels are pending upon entering stage $j$. If $2^j$ labels failed to find a free slot, all of their neighbors would be occupied by at least $2^j$ other labels placed during stage $j$, contradicting the entry bound. Induction terminates with zero unplaced labels. The total number of slots is $2^{\lfloor\log K\rfloor+2}-2<4K$. Concatenating the neighbor lists across groups and padding with a repeated position to a public length $D(L)$ gives the claimed bounds.
\end{proof}

Unlike random hash tables, the graph above may depend on $K$, and we do not need an optimal $O(L)$-degree expander: any fixed polynomial candidate list length $D(L)=L^{O(1)}$ adds only $O(\log L)$ to the PIR index length, as used in \cref{sec:elementary}.

\subsection{Data Structures}
Fix the radix $b=2^h$ with $h\ge u$ and $h=L^{o(1)}$, and set
\[
 \begin{gathered}
  \ell=1+\ceil{L/h},\qquad F=2^{\ceil{\log\ell}},\\
  M_0=D(L)(b-1)\ell,\qquad r=\ceil{\log(\max\{2,M_0\})},\qquad M=2^r.
 \end{gathered}
\]
Then $r=h+O(u)$, $F=\Theta(L/h)$, and $M=2^{O(h)}$. The PIR dimensions $(r,M)$ are identical at every recursive depth. At a node of array size $n$ and word width $w$, terminate the recursion when $n\le F$ by performing a full shared linear scan. Otherwise run epochs of exactly $\tau=n/F$ accesses, where both $n$ and $F$ are powers of two and the first access of an epoch occurs at time $t=0$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Stealth,
  font=\footnotesize,
  line width=0.55pt,
  store/.style={draw=black, fill=white, rectangle, minimum height=9mm, minimum width=18.5mm, align=center, inner sep=2.5pt},
  mpc/.style={draw=black, fill=black!6, rectangle, minimum height=8.5mm, minimum width=17mm, align=center, inner sep=2.5pt},
  lbl/.style={font=\scriptsize, inner sep=1.5pt, align=center}
]
  \node[store] (child) {Child map\\[-1pt]{\scriptsize size $n/2$}};
  \node[store, right=11mm of child] (dense) {Dense array\\[-1pt]{\scriptsize indexed by $\pi$}};
  \node[mpc, right=11.5mm of dense] (mux1) {Row \textsf{MUX}\\[-1pt]{\scriptsize select by $\sh{f}$}};
  \node[store, right=11mm of mux1] (sched) {Schedule array\\[-1pt]{\scriptsize indexed by $\rho$}};

  \node[mpc, below=12mm of sched] (scan) {Interval scan\\[-1pt]{\scriptsize match time $t$}};
  \node[store, left=10.5mm of scan] (pir) {Replicated PIR\\[-1pt]{\scriptsize runs for $r_0$}};
  \node[mpc, left=18.5mm of pir] (mux2) {Unmask \& \textsf{MUX}\\[-1pt]{\scriptsize select by $\sh{f}$}};

  \draw[->] ($(child.west)+(-5.5mm,0)$) node[left, lbl] {$\sh{x}$} -- (child.west);
  \draw[->] ($(child.north)+(0,4.2mm)$) node[above, lbl] {$\pi(n{+}t)$} -- (child.north);
  \draw[->] ($(mux1.north)+(0,4.2mm)$) node[above, lbl] {$\sh{\rho(\tau{+}t)}$ ($f{=}0$)} -- (mux1.north);

  \draw[->] (child.east) -- node[above=1pt, lbl] {open\\[-2pt]$r_0$} (dense.west);
  \draw[->] (dense.east) -- node[above=1pt, lbl] {$\sh{f},\sh{p}$} (mux1.west);
  \draw[->] (mux1.east) -- node[above=1pt, lbl] {open\\[-2pt]row} (sched.west);

  \draw[->] (sched.south) -- node[right=1.5pt, lbl] {$\ell$ shares} (scan.north);
  \draw[->] (scan.west) -- node[above=1pt, lbl] {$\sh{c}$} (pir.east);
  \draw[->] (pir.west) -- node[above=1pt, lbl] {$\sh{v_{\mathrm{log}}\oplus\mathrm{pad}}$} (mux2.east);

  \draw[->] (scan.south) -- ++(0,-4mm) -| node[pos=0.25, below=1pt, lbl] {$\sh{\mathrm{pad}}$} (mux2.south);

  \coordinate (v0a) at ($(dense.south)+(0,-5.5mm)$);
  \coordinate (v0b) at (mux2.north |- v0a);
  \draw[->] (dense.south) -- (v0a) -- node[above=1pt, lbl] {$\sh{v_0}$ ($f{=}0$)} (v0b) -- (mux2.north);

  \draw[->] (mux2.west) -- ++(-6mm,0) node[left, lbl] {$\sh{v}$};

  \node[anchor=north, font=\scriptsize] at ($(current bounding box.south)+(0,-2.5mm)$) {%
    \tikz[baseline=-0.6ex]\draw[fill=white,draw=black] (0,0) rectangle (2.6mm,2.2mm);~Holder storage / lookup\qquad
    \tikz[baseline=-0.6ex]\draw[fill=black!6,draw=black] (0,0) rectangle (2.6mm,2.2mm);~Private MPC%
  };
\end{tikzpicture}
\caption{Dataflow of a single access at time $t$ using independent permutations $\pi$ and $\rho$. Only the version label $r_0$ and one schedule row index are opened to the holders $\HH_1,\HH_2$; all selection, interval matching, and unmasking remain secret shared.}\label{fig:directory}
\end{figure}

Call the $n$ array entries at the start of an epoch the \emph{snapshot}. Every request---even a read---installs a fresh random version label \cite{fno}. Number the versions $0,\dots,n+\tau-1$ in snapshot order followed by creation order, so dynamic version $j$ has number $n+j$ and is created by request $j$. Write $[m]_0=\{0,\dots,m-1\}$.

At epoch initialization, the builder samples two independent uniform permutations
\[
 \pi:[n+\tau]_0\longrightarrow[n+\tau]_0,\qquad
 \rho:[2\tau]_0\longrightarrow[2\tau]_0.
\]
As illustrated in \cref{fig:directory}, $\pi$ assigns version labels, while $\rho$ assigns physical schedule rows to $\tau$ dynamic schedules and $\tau$ dummy schedules. A label identifies a version; a row tells the holders which schedule row to fetch while its contents stay secret shared. Each nonterminal node maintains four components:
\begin{description}
\item[Dense array (indexed by label).] At snapshot label $\pi(i)$ store two-holder additive shares of $(0,0,V_i)$, where $V_i$ is the snapshot word. At dynamic label $\pi(n+j)$ store shares of $(1,\rho(j),0^w)$. The builder routes the snapshot and dummy values privately using \cref{lem:route}, and shares the flag and pointer columns directly. For each time $t\in[\tau]_0$, a separate pair of shares stores the dummy pointer $\rho(\tau+t)$.
\item[Schedule array (indexed by row).] Each of the $2\tau$ rows contains $\ell$ padded entries. Row $\rho(j)$ records the placements of dynamic version $j$: a half-open time interval, a candidate index in $[M]_0$, and a fresh $w$-bit one-time pad. Dummy rows and unused entries store empty intervals. The builder sends fresh independent additive shares of every field, including zeros, so occupancy is hidden.
\item[Recursive label map.] For the recursive position map \cite[Fig.~2]{fnofull}, use $(\log n+1)$-bit labels and pack the initial snapshot labels $\pi(0),\dots,\pi(n-1)$ in consecutive pairs into a child DORAM of size $n/2$ and width $2(\log n+1)$ with independent coins.
\item[Shared log and masked replicas.] Maintain a secret-shared append-only log of the snapshot and all updates together with their logical indices. The dynamic tables built from this log are stored as identical replicas at the holders, protected by fresh one-time pads~\cite{fnofull}, containing no plaintext labels; only table sizes and build times are public.
\end{description}

Opening a schedule row only on dynamic hits would leak whether an address had been touched since the snapshot, and reusing a single dummy row would leak whether two consecutive requests hit distinct snapshot addresses or the same address. Opening one row per access with a fresh time-specific dummy pointer eliminates both leaks.

\begin{lemma}[Joint distribution of opened indices]\label{lem:joint}
For every logical access history within an epoch, the sequence of labels and the sequence of schedule rows opened to the holders are distributed as two independent ordered samples without replacement from $[n+\tau]_0$ and $[2\tau]_0$, respectively.
\end{lemma}
\begin{proof}
Let $a_t$ be the version number stored at the logical address requested at time $t$ just before the access. Every hit creates a new version and invalidates the old one, so all $a_t$ are pairwise distinct. Define
\[
 b_t=\begin{cases}
  \tau+t & \text{if } a_t<n,\\
  a_t-n  & \text{if } a_t\ge n.
 \end{cases}
\]
The first branch is strictly increasing in $t$, the second branch is injective across distinct dynamic versions, and their ranges are disjoint. Thus both $(a_t)$ and $(b_t)$ are injective functions of the logical address sequence alone, independent of $(\pi,\rho)$. The opened pairs are $(\pi(a_t),\rho(b_t))$. Conditioning on any prefix simply removes the previously opened values from the two codomains, which also covers adaptive logical sequences chosen from previous ideal outputs and external coins.
\end{proof}

\subsection{Dynamic Table Maintenance}
The update counter determines the rebuild calendar \cite[Sec.~6.2]{fnofull}. Before request $t$, the log holds $t$ dynamic updates after the snapshot. Expanding $t$ in base $b$ partitions these updates, oldest first, into runs of sizes $b^i$ in nonincreasing size order, with at most $b-1$ runs at each scale $i$ ranked from oldest to newest. Appending a new update merges completed groups of $b$ runs, and only the resulting run produced by the carry is built.

Explicitly, after $s$ updates ($1\le s<\tau$), set
\begin{equation}\label{eq:calendar}
 k=b^{\max\{i:\,b^i\mid s\}},\qquad
 j=(\lfloor s/k\rfloor\bmod b)-1,\qquad
 e=\min\bigl\{\tau,\,bk(\lfloor s/(bk)\rfloor+1)\bigr\}.
\end{equation}
Build the $k$-entry run covering update numbers $[s-k,s)$ at slot $(k,j)$ and discard all smaller runs. This run persists for query times $[s,e)$, disappearing at the next carry out of that base-$b$ digit while earlier surviving runs keep their ranks. Each dynamic version enters at most one run per scale, and at $s=\tau$ the node refreshes.

The builder precomputes the position schedule \cite[Fig.~2]{fnofull}: the run built at time $s$ always holds the distinct labels $\pi(n+s-k),\dots,\pi(n+s-1)$, regardless of whether their logical addresses coincide. Applying \cref{lem:place} to these labels determines the placement of every update in the global candidate list, which concatenates all scales, slots, and neighbor positions in a fixed public order padded to length $M$. At initialization, the builder records each update's candidate index and fresh pad for interval $[s,e)$ in its schedule row. When a run becomes due, the parties XOR each log entry in shares with its assigned pad, pad with independently shared uniform fillers, privately route the masked words to their target slots via \cref{lem:route}, and open the masked table to both holders. The builder recomputes placements on demand to avoid storing large graphs.

\subsection{Access Protocol}
Every step below that depends on a secret bit is evaluated inside the private circuit, and only the stated values are opened.
\begin{enumerate}
\item Call the child DORAM once on $\sh{\lfloor x/2\rfloor}$, replacing component $x\bmod 2$ with the builder's private input $\pi(n+t)$ while preserving the other component. Select the old component privately and open its label $r_0$ to the holders alone.
\item The holders input their dense-array shares at $r_0$, obtaining $\sh{f},\sh{p},\sh{v_0}$. Privately select $\sh{p}$ if $f=1$ and the dummy pointer for time $t$ otherwise, then open the selected row index to the holders alone. They input their shares of that schedule row and scan its $\ell$ intervals in MPC to select the matching candidate index and pad for time $t$, defaulting to zero if no interval matches.
\item Each holder locally enumerates the $D(L)$ candidate slots for $r_0$ in every active run, padding absent slots and the tail of the list with zeros to length $M$. Invoke \cref{lem:pir} unconditionally, unmask the returned sharing, and use $\sh{f}$ to select between the unmasked word and $\sh{v_0}$. Output fresh shares of the retrieved word, compute the updated word, and append it together with $\sh{x}$ to the shared log.
\item Increment $t$ and execute either the scheduled run build from \eqref{eq:calendar} or an epoch refresh.
\end{enumerate}

At refresh ($t=\tau$), use shuffle-and-filter \cite[Fig.~3]{fnofull}: associate each shared log entry with its label input by the builder, apply two independent private shuffles of the $(n+\tau)$ triples chosen successively by $\HH_1$ and $\HH_2$ via \cref{lem:route}, and open the shuffled labels to the holders alone. Release the public bit vector marking previously opened labels as obsolete. On the $n$ surviving triples, open the logical-index column to the builder alone; the builder now holds a permutation of $[n]_0$ and uses \cref{lem:route} to route the surviving shared values back into index order, starting a fresh epoch. Whenever a parent refreshes at the same step, its child is discarded and reinitialized from the parent's fresh labels rather than refreshed separately. For consecutive nonterminal depths, the child epoch length is exactly half the parent's, so this rule never interrupts an ongoing child epoch.

\begin{proposition}[Correctness]\label{prop:correct}
For every input array, access sequence, and realization of the protocol's randomness, every access returns the exact logical word and every epoch refresh restores the exact logical array.
\end{proposition}
\begin{proof}
Induct upward from the terminal linear scan. The child map stores the current version label of every parent address and atomically retrieves the old label while installing $\pi(n+t)$. Snapshot labels select the dense snapshot word $V_i$. For any dynamic version created at $j<t$, the base-$b$ digit partition contains a unique active run covering $j$, whose persistence interval in \eqref{eq:calendar} contains $t$. Deterministic placement and exact PIR recover the corresponding masked word, which unmasks to the logged value. Every access installs a fresh label, so a version is obsolete if and only if its label was opened during the epoch. Filtering out opened labels leaves exactly one live record per logical index.
\end{proof}
\section{Perfect Security}\label{sec:account}

\subsection{Single-Party Simulation}
\begin{theorem}[Single-party simulation]\label{thm:sec}
Instantiated with any perfectly private, exact two-server PIR as in \cref{lem:pir}, the protocol of \cref{sec:compact} realizes the DORAM functionality of \cref{sec:model} with perfect security against one static semi-honest corruption.
\end{theorem}
\begin{proof}
Work in the hybrid model providing ideal private circuits together with the private routing of \cref{lem:route} and the replicated lookup of \cref{lem:pir}, assuming by induction that the child DORAM is ideal. Interface shares are refreshed whenever converting between the child, private inputs, and two-holder shares; a corrupted party retains previously sampled shares on repeated local reads and receives fresh shares only upon fresh sharing. Given the corrupted party's boundary shares so far, the simulator preserves the joint law of the transcript prefix and retained state, including coins and local probes.

\emph{Corrupted builder.} Sample the builder's actual permutations $(\pi,\rho)$ and one-time pads. The simulator locally computes every table injection, interval, and routing instruction, executing the real protocol on known inputs and calling hybrid simulators on unknown shares. Neither the opened version label nor the opened schedule row is revealed to the builder, and the blinded PIR target $z$ in \cref{lem:pir} is independently uniform given the builder's state. At refresh, conditioned on all of the builder's coins, the composite holder shuffle is uniformly random and hidden. Fix any history. A weight-$\tau$ deletion vector and an order of the $n$ live indices leave only the ordering of obsolete records free. Each pair thus has conditional probability $\tau!/(n+\tau)!$. Sampling these two objects and executing the final private route reproduces the builder's view exactly, as the builder never sees the shuffled labels.

\emph{Corrupted holder.} At initialization, all dense-array, dummy-pointer, and schedule shares held by the corrupted holder are independently uniform and independent of the underlying labels; sample and store them. At each run build, fresh independent pads at every placement, independent uniform filler strings, and hidden routing injections ensure that the opened masked table is uniformly random over strings of its public length, even conditioned on all prior tables and the holder's schedule shares; in particular, stale versions never reuse a pad across builds. Fixing one pad share leaves the pad uniform. Even a previously read row exposed only its index and one share, never the pad. On each access, use \cref{lem:joint} to sample one unused label from $[n+\tau]_0$ and one unused schedule row from $[2\tau]_0$ independently. All local reads follow deterministically from the simulated arrays, and the interval scan and PIR call expose only fresh shares and the simulatable query view of \cref{lem:pir}.

At refresh, the corrupted holder knows its own shuffle, while the honest holder applies an independent uniform shuffle. Conditioned on all prior openings, the shuffled label sequence is a uniform permutation of $[n+\tau]_0$, and the simulator sets the deletion bits deterministically from the previously sampled label sequence rather than independently. If $U$ is the set of opened labels and $z_i$ the shuffled labels, the public bits are $[z_i\in U]$. The surviving index permutation stays hidden from the holders.

\emph{Composition.} The terminal scan hides its index. At every nonterminal node, the child is invoked once per access with a fixed public circuit. For a corrupted builder, the new label input is already known to the simulator; for a corrupted holder, the child receives only fresh shares. Passing each party's actual boundary input and prescribed output shares to the child simulator preserves correlations across depths even though party roles remain fixed. On a simultaneous reset, the parent replaces the child once; no discarded child refresh is simulated. Each single-step conditional distribution holds given the simulated transcript prefix and the next ideal shares, so induction on accesses and standard sequential composition replace all hybrids with their perfect instantiations.
\end{proof}

\subsection{Communication Accounting}\label{sec:cost}
\begin{lemma}[Node cost]\label{lem:account}
At a nonterminal node of size $n$ and width $w$, initialization requires $O(n(w+L))$ bits of storage and communication, excluding the child. Each access incurs
\[
 O\bigl((w+L)\ell + q + wa\bigr)
\]
amortized communicated bits at that node, including refreshes. The same $O(n(w+L))$ communication bound covers discarding and reinitializing the node at a parent epoch boundary.
\end{lemma}
\begin{proof}
The dense array, append-only log, and active masked replicas occupy $O(n(w+L))$ bits. The schedule array has $2\tau$ rows of $\ell$ entries, each of width $O(w+L)$ since $r=O(L)$, giving total volume $O(\tau\ell(w+L))=O(n(w+L))$, which also bounds its sharing, builder pad storage, and initial routing. Across one epoch of $\tau$ updates, summing run sizes counts at most $\tau\ell$ placements, costing $O(\tau\ell(w+L))$ bits for masking and routing (and $O(t\ell(w+L))$ on any prefix of $t$ accesses). An epoch refresh performs two shuffles, openings, a final route, and fresh initialization in $O(n(w+L))$ bits, or $O(F(w+L))=O(\ell(w+L))$ amortized per access. Scanning one schedule row takes $O(\ell(w+L))$ Boolean gates, and adding \eqref{eq:pir} completes the bound.
\end{proof}

\begin{proposition}[Transfer from PIR]\label{prop:transfer}
For upload $q$ and private decoding cost $a$ in \cref{lem:pir}, the total communication over $T$ accesses is
\begin{equation}\label{eq:transfer}
 O\bigl(Nd+T((d+L^2)\ell+Lq+(d+L^2)a)\bigr).
\end{equation}
Thus $q=O(L\ell)$ and $a=O(\ell)$ suffice for \eqref{eq:main}. If public retrieval parameters and workspace use $N^{o(1)}$ bits per data bit, total storage is $O(Nd)$ bits. If each single-bit PIR evaluation takes at most $W$ local work, total local work over $T$ accesses is
\[
 O\bigl(Nd\,\poly(L) + P_{\mathrm{pub}} + Td(M+W)\poly(L)\bigr),
\]
where $P_{\mathrm{pub}}$ is the one-time local parameter generation time (allowing expected time for exact sampling).
\end{proposition}
\begin{proof}
Word widths below the root are at most $2(L+1)$ and array sizes halve at each depth, so the initial volumes of \cref{lem:account} sum to $O(Nd)$ bits. At most $\lfloor T/\tau\rfloor$ replacements occur at any nonterminal node, including parent-triggered resets, and the terminal scan costs $O(F(w+L))$ bits per access. For nonterminal widths $w_i$, $\sum_i q\le Lq$ but $\sum_i w_i a\le(d+2L(L+1))a$. Summing \cref{lem:account} gives \eqref{eq:transfer}. For local work, each build touches only its active records and their $\poly(L)$ candidate lists, setup enumerates runs from the update counter without visiting empty slots, dummy candidate lists are formed only on demand, and retrieval workspaces are recycled across calls.
\end{proof}

\paragraph{Rounds and local work.}
Balanced comparisons in parallel take $O(u)$ rounds per depth. Routing, multiplexing and binary inner products have constant multiplication depth. With the $O(\log F)$-round terminal scan this gives $O(Lu)$ rounds including refreshes. For MetaDORAM2 we use \cite[Sec.~6.5]{fnofull}. With tabulated hashes, $K$ augmentations scan $O(K^2 L)$ edges per $K$-record build. Charging $O(KL)$ per record over $\poly(L)$ levels gives the conservative work bound in \cref{tab:results}.

\paragraph{Theoretical ablation.}
At $d=\Theta(L^2)$ and fixed radix, changing PIR leaves the $\Theta(N\ell)$ pad slots intact; explicit placement removes subset tests, not slots. Our $N/F$-access epochs use $2N\ell/F$ slots and $O(Fd)$ refresh bits per access. $F=\Theta(\ell)$ gives linear space within the access budget.

Conversely, keep our $M$ candidates. Grouping $g$ words for balanced XOR lookup \cite[App.~A]{fnofull} costs $\Theta(M/g+gd)=\Omega(\sqrt{Md})$, above the entire budget when $h=\omega(u)$ since $M\ge 2^h-1$. Finally, uploading independently per bit replaces $Lq$ in \eqref{eq:transfer} by $O((d+L^2)q)$, losing a factor $\Theta(L)$ in the sufficient upload budget. These comparisons fix the indicated modules; they are not general lower bounds.

\paragraph{Finite checks.}
We ran three processes over local sockets with $b=16$, 128-bit words, a 16-word scan cutoff and uniform addresses (seed 1701), alternating reads and writes. We count all interparty payloads, including refreshes, and check each output against a plain array. We use finite graphs with full-list fallback and direct XOR lookup, not the asymptotic disperser. In \cref{tab:epoch}, increasing $F$ from 1 to 4 cuts root plan space by $75\%$ but more than doubles refresh traffic.

\begin{table}[htb]
\centering\footnotesize
\caption{$N=T=4096$. Plan (one holder's root schedule) and Init: bytes per word. Other columns: bytes per operation. Access includes Refresh; Total adds setup.}\label{tab:epoch}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
$F$ & Plan & Init & Refresh & Access & Total \\
\midrule
1 & 160 & 1,156.7 & 6,725.0 & 20,658.5 & 21,815.2 \\
2 & 80 & 717.6 & 9,269.5 & 21,703.0 & 22,420.6 \\
4 & 40 & 498.1 & 14,486.5 & 25,394.0 & 25,892.1 \\
8 & 20 & 388.3 & 25,048.5 & 34,317.9 & 34,706.2 \\
16 & 7 & 331.4 & 46,268.5 & 53,696.1 & 54,027.5 \\
\bottomrule
\end{tabular*}
\end{table}

At $F=4$, replacing XOR by one cycle lift raises lookup traffic from 6,387.5 to 12,268.6 bytes per access. Repeated and bit-reversed addresses give the same per-step phase counts as uniform addresses with XOR. Appendix~\ref{app:witnesses} details the checks. They do not establish security.
\section{Elementary Operating Points}\label{sec:elementary}

\subsection{Binary Retrieval Identities}
For $v$ coordinates, write $\lambda^U=\prod_{j\in U}\lambda_j$ with $\lambda^\emptyset=1$. Identities are evaluated over $\F$ on Boolean inputs; reduced expressions apply $z^2=z$, whereas \cref{sec:gap} preserves formal (unreduced) table polynomials for substitution. Introduce a bit variable $y_U$ for each subset $U$ in a query dictionary $\cU$ of subsets of $[v]=\{1,\dots,v\}$. A \emph{design} is an identity
\begin{equation}\label{eq:design}
 G(\lambda,y)=\sum_{A\in\cA}\lambda^A f_A(y),\qquad
 \Delta G := G\bigl(\lambda,y+(\lambda^U)_{U\in\cU}\bigr)+G(\lambda,y) = \lambda^{[v]}.
\end{equation}
Define $\cost(\mathcal B)=\sum_{B\in\mathcal B}2^{|B|}$.

\begin{lemma}[Design lookup]\label{lem:design}
For $v\ge r$, a design \eqref{eq:design} yields a perfectly private, exact binary two-server PIR with per-holder query length $\cost(\cU)$, per-holder answer length $\cost(\cA)$, and binary linear decoding.
\end{lemma}

\begin{lemma}[Iterated cycle lift]\label{lem:lift}
For every integer $k\ge 1$ and power of two $s\ge 1$, there is an explicit design on $v=s(k+1)-1$ positions with
\[
 P\le v^{s-1},\qquad \cost(\cU)\le sP\,2^k,\qquad \cost(\cA)\le P\,2^{s-1},
\]
where $P$ bounds the number of expanded terms prior to cancellation.
\end{lemma}
Appendix~\ref{app:gap} proves both lemmas by the target-dependent table shift and the odd-cycle lift \cite[Sec.~4]{rag}, respectively.

\paragraph{Instantiation A.}
Set $h=u$, so $r=O(u)$. Pick a constant power of two $s$ large enough that $k=\lceil(r+1)/s\rceil\le u/4$ for all sufficiently large $N$ (or pick the smallest such $s$ from the public $r$ if the degree of \cref{lem:place} is not fixed in advance). Then $P=u^{O(1)}$ and both $\cost(\cU)$ and $\cost(\cA)$ are at most $L^{1/2}$.

\paragraph{Instantiation B.}
Set $k=\lfloor u/8\rfloor$, let $s$ be the largest power of two not exceeding $u/(16\lceil\log u\rceil)$, and put $h=\lfloor sk/2\rfloor$. Then $h=\Theta(u^2/\log u)$, $r\le h+O(u)\le v$, and $\log P\le s\log v\le u/8$ for large $N$, so both query and answer lengths are at most $2^{u/4+o(u)}\le L^{1/2}$.

In both A and B, we enumerate terms directly, merge identical query sets, and evaluate only on the $M$ actual candidate indices, taking $M\poly(L)$ local work per bit. Since $L^{1/2}=O(\ell)$, \cref{prop:transfer} establishes rows A and B of \cref{tab:results}. (Here and below, any failed public size check at small $N$ falls back to a shared linear scan without depending on secret data.)

\subsection{One-Position Lowering Circuit}\label{sec:gap}
We use the gap-one tower of \cite[Sec.~9.1]{rag}. After $J=\lceil\log(r+1)\rceil-1$ lifts, the query and answer costs satisfy
\[
 \log\cost(\cU)\le J^3/3+O(J^2),\qquad \log\cost(\cA)\le J^2+O(J).
\]
Each stage $j$ lowers the answer-size cap from $2j-1$ to $j$ without changing $\Delta G$. Appendix~\ref{app:gap} gives the circuit and counts the reachable sets.

For $h=2^{\lfloor c_1u^{1/3}\rfloor}$, $0<c_1<\sqrt[3]{6}$ rational, $J=c_1u^{1/3}+O(1)$. Hence $\cost(\cU)\le L^{c_1^3/3+o(1)}=O(L\ell)$ and $\cost(\cA)=L^{o(1)}=O(\ell)$. The scan costs $2^{r+o(r)}$ operations per bit.
\section{Superpolylogarithmic Fanout}\label{sec:strong}
In the unique multilinear expansion of a Boolean function, call $|A|$ the \emph{answer size} and $|S|$ the \emph{table degree} of a term $\lambda^A\prod_{U\in S}y_U$. The sole external algebraic input for C and C$^+$ is the following property.

\begin{definition}[Lowering property $\mathcal{L}_\alpha$]\label{def:lowering}
We say that $\mathcal{L}_\alpha$ holds if, for every term of answer size $t$, positive table degree $D$, and integer $1\le g\le t$ satisfying
\begin{equation}\label{eq:criterion}
 \alpha g + 3\log D < t,
\end{equation}
the term can be replaced by a sum with the same shift difference $\Delta$, answer sets contained in the original answer set and of size at most $t-g$, and table degree at most $D+8g$, such that every new query set is either an old query set or an old query set with one position adjoined.
\end{definition}

Ragavan \cite[Proposition~5.7, Theorem~5.3]{rag} establishes $\mathcal{L}_{24}$, and Theorem~6.22 of the same work establishes $\mathcal{L}_{12}$ since its slope $7+\Lambda$ has $\Lambda<5$. Specifically, the ordinary degree bound $2^{\alpha g}D^3$ is at most $2^t-1$ by integrality under \eqref{eq:criterion}, enabling Proposition~5.7 with entry-degree increment $8g$ (terms independent of $y$ have zero difference and drop out). Only existence is needed.

\begin{lemma}[Asymmetric dictionaries]\label{lem:dict}
Let $(\alpha,\nu)\in\{(24,17),(12,8)\}$ and assume $\mathcal{L}_\alpha$. Set $J=\lceil\log(r+1)\rceil-1$. For all sufficiently large $r$, a design exists on $v=2^{J+1}-1\ge r$ positions with table degree at most $2^{J+32}=O(r)$, together with explicitly enumerable supersets of its query and answer dictionaries satisfying
\begin{align}
 \log\cost(\cU) &\le (\nu/2)J^2 + O(J\log J), \label{eq:q} \\
 \log\cost(\cA) &\le 3J^2 + O(J\log J). \label{eq:a}
\end{align}
\end{lemma}

By \cref{lem:design}, $q=2q_0$ and $a=O(a_0)$ for $q_0=\cost(\cU)$, $a_0=\cost(\cA)$. We tabulate a linear map per query for C and solve for bounded-degree coefficients for C$^+$. Appendix~\ref{app:synthesis} gives the proof and both systems.

\paragraph{Instantiation C.}
For $h=2^{\lfloor c_2\sqrt{u}\rfloor}$, the exponents of $L$ in $q_0,a_0$ are at most $(\nu/2)c_2^2+o(1)$ and $3c_2^2+o(1)$. For fixed rational $0<c_2<1/2$ under $\mathcal L_{12}$ (or $c_2<\sqrt{2/17}$ under $\mathcal L_{24}$), both lengths are below $L^{1-\epsilon}$ for some $\epsilon>0$. Tabulation takes $2^{O(L^{1-\epsilon})}=N^{o(1)}$ time and space; evaluation takes $O(Ma_0)$ work per bit.

\paragraph{Instantiation C$^+$.}
Take any fixed rational $0<c<1/\sqrt{3}$ and set $h=2^{\lfloor c\sqrt{u}\rfloor}$. Under $\mathcal{L}_{12}$, \cref{lem:dict} gives
\[
 q_0\le L^{4c^2+o(1)},\qquad a_0\le L^{3c^2+o(1)},
\]
with the first exponent strictly below $2$ and the second strictly below $1$. Since $h=L^{o(1)}$, both bounds satisfy \cref{prop:transfer}, and public synthesis plus online evaluation take $2^{O(hu)}=N^{o(1)}$ time and space. Under $\mathcal{L}_{24}$ alone, the same argument holds for any $0<c<2/\sqrt{17}$.

For $c=11/20$ under $\mathcal L_{12}$ the leading exponents are $1.21$ and $0.9075$. These bounds certify the asymmetric budgets, not a symmetric $O(\ell)$ budget.

An independent route using a nonbinary decoder \cite{bpp} appears in Appendix~\ref{app:synthesis}.

\begin{proof}[\cref{thm:main}]
Combine \cref{prop:correct,thm:sec,prop:transfer} with A through C$^+$. Public synthesis depends only on $N$ and fixed parameters and takes $2^{o(L)}$ work, within the $Nd\,\poly(L)$ setup budget.
\end{proof}
\section{Write Lower Bound for Immutable Tables}\label{sec:lower}
We isolate the cost of dynamization \cite{bs,mryy} from the cost of lookup.

\paragraph{Charged dynamization model.}
Track $t$ distinct arrivals that stay live until the end of the interval. After each insertion, at most $R\ge1$ searchable tables partition them. Each old table may lose records and split its remainder into free pieces. The other records and the arrival form fresh tables, at one write per record in them. Only final tables count; capacities are unlimited. We allow an uncharged snapshot and free deletion of obsolete records but not free merges, in-place insertions, coding or an uncharged searchable log.

\begin{theorem}[Exact write distribution]\label{thm:binom}
For every integer $k\ge 0$, at most $\binom{R+k}{R}-1$ tracked arrivals can incur at most $k$ writes apiece. Over a known horizon of $t$ insertions, the exact minimum total number of writes is
\begin{equation}\label{eq:binom}
 B_R(t)=\sum_{k\ge 0}\left(t+1-\binom{R+k}{R}\right)_+,
 \qquad (x)_+=\max\{x,0\}.
\end{equation}
\end{theorem}
Appendix~\ref{app:writes} proves this theorem and the next lemma by a reverse count of write allowances and an entropy potential.

\begin{lemma}[Entropy lower bound]\label{lem:entropy}
For every $t\ge 1$,
\[
 B_R(t)\ge t\max\left\{1,\,\frac{\log(t/R)}{\log(R+1)}\right\}.
\]
\end{lemma}

\begin{corollary}[Matching bound across the recursion]\label{cor:lower}
Consider the paired recursion and epoch lengths of \cref{sec:compact}. Suppose every access creates a fresh version at every nonterminal depth, each such node operates in the charged model with $\log(R+1)=O(h)$ and pays at least $\beta w$ communicated bits per write for a constant $\beta>0$, and charges sum across depths. Then there exists a single logical access sequence incurring amortized communication
\[
 \Omega\left((d+L^2)\frac{L}{h}\right)
\]
bits over every positive multiple of $N$ accesses.
\end{corollary}
\begin{proof}
Let $\operatorname{rev}_a$ reverse $a$ bits and set the root address at step $s$ to $x_s=\operatorname{rev}_L(s\bmod N)$. At depth $i$ (where $n=2^{L-i}$), the induced address is
\[
 \floor{x_s/2^i}=\operatorname{rev}_{L-i}(s\bmod n),
\]
so every $n$ consecutive accesses are distinct at depth $i$. Within each epoch, track the first $t=\tau-1$ creations, which all remain live until the epoch reset. For $0\le i\le\lfloor L/2\rfloor$, we have $\log t=\Theta(L)$ since $\log F=O(u)$, whereas $\log R=O(h)=o(L)$. Applying \cref{lem:entropy} yields an average communication of $\Omega(wL/h)$ bits per access at each such depth, where $w=d$ at the root and $w=\Theta(L)$ below. Summing across depths over any multiple of $N$ accesses proves the bound.
\end{proof}

Our calendar uses $R\le(b-1)\ell$, giving $\log(R+1)=O(h)$, and transmits fresh tables at linear bit cost in their payload. The converse applies only to separately charged rebuilds, even with free lookup; it is not a lower bound for arbitrary DORAMs.
\section{Open Problems}\label{sec:open}
\paragraph{Short words.}
For $d=\Theta(L)$ the position map dominates \eqref{eq:main}. Can updates to several levels share a communicated representation while keeping individual entries recoverable under perfect security?

\paragraph{Local work.}
Can a uniform linear-space protocol retain the $\poly(L)$ work per bit of A at $h=\omega(u)$, without scanning the entire candidate list?

\appendix
\renewcommand*{\theHsection}{appendix.\Alph{section}}
\section{Binary Retrieval and One-Position Lowering}\label{app:gap}
\begin{proof}[\cref{lem:design}]
Pad indices to $v$ bits. For target $i\in\bits^v$, sample independent uniform tables $Y_U\in\bits^{2^{|U|}}$ for each $U\in\cU$, send $(Y_U)$ to $\HH_1$, and send $\HH_2$ the same tables with entry $i_U$ flipped in each $Y_U$. Each marginal is uniform. Writing $Y[z]=(Y_U[z_U])_{U\in\cU}$ for a database bit $x_z$, each holder computes and returns
\[
 B_{A,\gamma}=\bigoplus_{z:\,z_A=\gamma} x_z f_A(Y[z]) \qquad (A\in\cA,\ \gamma\in\bits^{|A|}).
\]
The decoder XORs the entries with $\gamma=i_A$ across all $A\in\cA$ from both answers. Fixing $z$ and setting $\lambda_j=\mathbf{1}[z_j=i_j]$, the two holders' table evaluations differ by the shift $(\lambda^U)_{U\in\cU}$ in \eqref{eq:design}, and selecting $\gamma=i_A$ multiplies each term by $\lambda^A$. Hence the coefficient of $x_z$ is $\Delta G(\lambda,Y[z])=\lambda^{[v]}=\mathbf{1}[z=i]$.
\end{proof}

\begin{proof}[\cref{lem:lift}]
Start on $k$ positions with $G=y_{[k]}$. To lift a design on $m$ positions, place $2m+1$ positions on an odd cycle. For each pivot $p$, let $I_p$ be the $m$ positions immediately following $p$ in cyclic order, let $G_p$ be the design relabeled onto $I_p$, and set
\[
 G^\uparrow=\sum_p \lambda_p G_p G_{p+m}.
\]
For each pivot $p$, the product of $\lambda_p$ with both shift differences equals $\lambda^{[2m+1]}$, and the odd number of pivots leaves one copy. The cross term $\lambda_p \lambda^{I_p} G_{p+m}$ cancels the symmetric cross term at pivot $p+m$, since $\{p\}\cup I_p=\{p+m\}\cup I_{p+2m}\pmod{2m+1}$. After $\log s$ lifts, every expanded term has $s$ leaves with $k$-position query sets and $s-1$ pivots forming its answer set, with at most $v$ pivot choices per internal node.
\end{proof}

\begin{lemma}[Coefficient circuit for lowering]\label{lem:gap}
Let $f(y)$ be homogeneous of formal degree $D\ge 1$ over $\F$, let $|A|=t$, and suppose $D\le 2^t-1$. Then $\lambda^A f(y)$ can be replaced, preserving its Boolean shift difference $\Delta$, by
\[
 \sum_{B\subsetneq A}\lambda^B f'_B(y)
\]
where each $f'_B$ has formal degree $D$ in $y$, and every original variable $y_U$ produces only $y_U$ and $y_{U\cup\{p\}}$ for $p\in A$. Given an arithmetic circuit of size $S$ for $f$ (counting inputs), circuits for all $f'_B$ can be constructed with total size and work $(S+1)2^{O(t)}$ up to $\poly(v)$ factors.
\end{lemma}
\begin{proof}
Fix a binary basis $(e_p)_{p\in A}$ of $K=\mathbb{F}_{2^t}$ and an $\F$-linear projection $P:K\to\F$ with $P(1)=1$. Set $Q=2^t-1$ and define
\[
 \theta=\sum_{p\in A} e_p(1+\lambda_p),\qquad
 z_U=\sum_{p\in A} e_p(y_U+y_{U\cup\{p\}}),\qquad
 \xi_U=z_U+\theta y_U.
\]
Under the shift $y_U\mapsto y_U+\lambda^U$ in \eqref{eq:design}, $z_U$ shifts by $\theta\lambda^U$ even when $U\cap A\ne\emptyset$, so each $\xi_U$ is shift-invariant. Apply $P$ coefficientwise to
\[
 \lambda^A f(y) + \theta^{Q-D}f(\xi).
\]
The second summand has zero shift difference on Boolean inputs. Expanding $f(\xi)$, the pure $(\theta y_U)$ term contributes $\theta^Q f(y)$, and since $1+\theta^Q=\lambda^A$ on $\bits^A$, the leading $\lambda^A$ terms cancel, leaving $f(y)$ plus terms of the form $\theta^{Q-i}$ ($1\le i\le D$) multiplying polynomials independent of $\lambda$. For every $1\le i\le D$, the binary weight of $Q-i$ is at most $t-1$; by Frobenius, every binary power of $\theta$ is affine in $\lambda_A$, so these terms have multilinear degree at most $t-1$ in $\lambda_A$. All variables outside $A$ are untouched, and formal homogeneity of degree $D$ in $y$ is preserved.

To build the circuits, find an irreducible polynomial for $K$ by trial division in $2^{O(t)}$ time. For each assignment to $\lambda_A\in\bits^t$, substitute the linear forms $\xi_U$ into the circuit for $f$, replace field operations with their binary-coordinate circuits, and apply $P$. A multilinear M\"obius transform over the $2^t$ assignments recovers the coefficient circuits $f'_B$. Since the circuit never applies $y_U^2=y_U$, formal homogeneity is maintained across subsequent substitutions.
\end{proof}

\paragraph{Instantiation B$^+$.}
Set $J=\lceil\log(r+1)\rceil-1$. Starting from the singleton seed, lift at stage $j=1,\dots,J$ to $v_j=2^{j+1}-1$ positions. Before lowering, the formal degree is $2^j$ and the maximum answer size is at most $2j-1$. Lower terms of answer size $t$ sequentially for $t=2j-1,2j-2,\dots,j+1$, merging coefficients with identical answer sets; since $2^j\le 2^t-1$, \cref{lem:gap} applies at every pass and reduces the answer-size cap to $j$.

The seed costs two query bits per holder. Each lift multiplies $\cost(\cU)$ by at most $v_j$ via cyclic images, and each of the $j-1$ lowering passes multiplies it by at most $1+2v_j$. Taking all answer sets of size at most $J$ yields
\[
 \begin{aligned}
  \log\cost(\cU)&\le 1+{}\sum_{j=1}^J\bigl(\log v_j+(j-1)\log(1+2v_j)\bigr)\le \frac{J^3}{3}+O(J^2),\\
  \log\cost(\cA)&\le J^2+O(J).
 \end{aligned}
\]
(Tracking reachable sets by creation stage gives the leading coefficient $1/3$, improving over the $1/2$ obtained by counting all subsets of size up to $1+\binom{J}{2}$.) At stage $j$, at most $2^{O(j^2)}$ answer sets appear even prior to lowering. A lift forms pairwise products of preceding coefficient circuits across pivots, so each lift or lowering pass multiplies one plus the collection size by at most $2^{O(j^2)}$. Across $O(J^2)$ lifts and passes, building and evaluating the final circuits at one database index takes $2^{O(J^4)}=2^{o(r)}$ work.
\section{Dictionary Bounds and Response Algorithms}\label{app:synthesis}
\begin{proof}[\cref{lem:dict}]
Start from the singleton seed on one position. In stage $j=1,\dots,J$, first lift to $v_j=2^{j+1}-1$ positions, which maps the current answer-size cap $T$ to $2T+1$ and at most doubles the table degree. Set $B_j=3(j+32)+1$ and $\eta=1-1/\alpha$, and run $\nu$ lowering passes, each setting
\begin{equation}\label{eq:pass}
 T'=\min\bigl\{T,\,\lfloor((\alpha-1)T+B_j)/\alpha\rfloor+1\bigr\}.
\end{equation}
For every term with $T'<t\le T$, lower by $g=t-T'$. Whenever $D\le 2^{j+32}$, we have
\[
 \alpha(t-T')+3\log D - t \le (\alpha-1)T - \alpha T' + 3(j+32) < 0,
\]
so \eqref{eq:criterion} holds and the degree grows by at most $8(T-T')$.

Let $T_j$ denote the cap after the $\nu$ ordinary passes of stage $j$, with $T_0=0$. Since $\eta^\nu<0.499$ for both pairs $(\alpha,\nu)$, induction on \eqref{eq:pass} gives $T_j\le \eta^\nu(2T_{j-1}+1)+B_j+\alpha\le 4096(j+32)$. At the final stage $J$, perform $2\alpha\lceil\log(J+2)\rceil$ extra passes, driving the cap down to $B_J+\alpha+O(1)=3J+O(1)$ by iterating $T'\le \eta T+B_J/\alpha+1$. To verify the degree hypothesis inductively even with these extra passes, note that stage $i$ adds at most $8(2T_{i-1}+1)$ to the degree, so at any point in stage $j$ the degree divided by $2^j$ is at most
\[
 1+8\sum_{i=1}^j 2^{-i}\bigl(8192(i-1+32)+1\bigr) < 2^{32}.
\]

To build the explicit query superset, start from the singleton seed, take all cyclic images on each lift, and on each pass keep all sets and adjoin every single position. Count this superset using rotation classes as in \cite[Lemma~5.19]{rag}, weighting each class of $s$-sets by $2^s$. Embedding the old cycle into the lifted cycle cuts the cyclic gap sequence in at most $s$ places, producing at most $s$ new classes. Each pass multiplies the weighted count by at most $1+2v_j$. Throughout the construction, $s\le 1+\nu J+2\alpha\lceil\log(J+2)\rceil=O(J)$, so lifts contribute $O(J\log J)$ to the logarithm, ordinary passes contribute $\sum_{j=1}^J \nu(j+O(1))$, and extra passes contribute $O(J\log J)$. Expanding each class to at most $v$ translates proves \eqref{eq:q}. Taking $\cA$ to be all subsets of size at most the final cap $3J+O(1)$ gives $\cost(\cA)\le\sum_{i\le 3J+O(1)}\binom{v}{i}2^i$, proving \eqref{eq:a}.
\end{proof}

\subsection{Tabulated Linear Answer Maps}
Given a public dictionary pair $(\cU,\cA)$, set $q_0=\cost(\cU)$ and $a_0=\cost(\cA)$. For each padded index $0\le i<M$, let $\delta_i\in\F^{q_0}$ concatenate the unit vectors at $i_U$ ($U\in\cU$) and let $\sigma_i\in\F^{a_0}$ concatenate the unit vectors at $i_A$ ($A\in\cA$). Introduce an unknown $a_0\times M$ binary matrix $W_y$ for every query vector $y\in\F^{q_0}$ and impose the public linear system
\begin{equation}\label{eq:matrix}
 \sigma_i^{\mathsf T}(W_y+W_{y+\delta_i})=e_i^{\mathsf T}
 \qquad (0\le i<M,\ y\in\F^{q_0}).
\end{equation}
\Cref{lem:design} guarantees a solution because each fixed query defines a linear answer map on the database. Conversely, any solution yields a perfectly private, exact PIR by returning $W_y x$ on database $x$ and taking the inner product with $\sigma_i$. Gaussian elimination solves \eqref{eq:matrix} in $2^{O(q_0+r+\log(2a_0))}$ time and space, and online evaluation takes $O(Ma_0)$ bit operations per database column.

\subsection{Bounded-Degree Design Synthesis}
\Cref{prop:transfer} permits $q=O(L\ell)$ while requiring only $a=O(\ell)$. When $q_0>L$, enumerating all $2^{q_0}$ queries in \eqref{eq:matrix} would violate the $N^{o(1)}$ work bound. Instead, set $D_*=2^{J+32}$ and solve directly for the design coefficients $c_{A,S}\in\F$ in
\[
 G=\sum_{A\in\cA}\ \sum_{\substack{S\subseteq\cU\\1\le |S|\le D_*}}
 c_{A,S}\,\lambda^A\prod_{U\in S}y_U.
\]
In the linear system $\Delta G=\lambda^{[v]}$, the column for $(A,S)$ is the parity sum of the Boolean-reduced monomials
\begin{equation}\label{eq:sparse}
 \lambda^{A\,\cup\,\bigcup_{U\in B}U}\prod_{U\in S\setminus B}y_U,
 \qquad \emptyset\ne B\subseteq S,
\end{equation}
where repeated monomials cancel in pairs. By \cref{lem:dict}, a solution exists. The system has at most $|\cA|(1+|\cU|)^{D_*}$ columns, each producing at most $2^{D_*}$ rows. Since $D_*=O(r)$ and $\log(2+|\cU|+|\cA|)=O(J^2)$, constructing, solving, and evaluating the resulting design per database column all take $2^{O(rJ^2)}$ time and space, including the scan over $M=2^r$ candidates.

\begin{remark}[Concrete constants]\label{rem:concrete}
The asymptotic bounds for C and C$^+$ carry very large concrete constants. At $N=2^{32}$ and $c=11/20$, for instance, $h=2<u=5$ lies outside the stated regime. Even $D(L)=1$ gives $r=6$, $J=2$, $v=7$, and a final cap of $3$; eight passes at the final stage fill all $127$ nonempty query sets, so the literal system \eqref{eq:sparse} with $D_*\ge 127$ would have $64(2^{127}-1)$ columns. \Cref{app:witnesses} records exact small-parameter witnesses to \eqref{eq:sparse} for $v\le 7$.
\end{remark}

\subsection{Alternative Quasipolynomial Route}
Ball, Podolskii, and Prior \cite[Theorem~22, Sec.~5.1]{bpp} give one-round PIR with $2^{O((\log\log M)^2)}$ communication and $\poly(M)$ work. Their decoder adds one field element to a signed sum of the others. The builder supplies the signs privately. Modular addition or subtraction costs $O(\log M)$ gates by carry propagation and conditional reduction. Thus for $h=2^{\lfloor c_0\sqrt u\rfloor}$ with $c_0>0$ sufficiently small, $q,a\le L^{2/3}$ independently of \cref{def:lowering}.
\section{Write Counts for Immutable Tables}\label{app:writes}
\begin{proof}[\cref{thm:binom}]
Fix $k\ge 0$ and read the history backwards. At any step boundary, let $f(x)$ be the number of writes remaining for record $x$ in the forward direction. Label each nonempty table by $\max_{x\text{ in table}}(k-f(x))_+$, sort the labels in nonincreasing order, and pad with zeros to length $R$. There are exactly $\binom{R+k}{R}$ such vectors.

Now reverse one insertion. Free pieces can only recombine into their unique source table. For every old source table whose maximum is attained by a record restored from a free piece, match that source to one such piece; distinct sources match distinct pieces, and each matched piece has label at least that of its source. Every remaining old source table attains its maximum on a record that incurs one more future write just before the insertion, so its label is at most $(p-1)_+$, where $p$ is the largest label among the fresh tables just after the insertion. Consequently, the sorted label vector never increases lexicographically. Whenever $p>0$, at least one entry equal to $p$ disappears from the fresh tables and every unmatched replacement is strictly smaller than $p$, forcing a strict lexicographic decrease. Any arrival with at most $k$ total writes has at most $k-1$ future writes right after arrival, so its fresh table has positive label, whence $p\ge 1$. At most $\binom{R+k}{R}-1$ strict decreases can occur, proving the per-$k$ bound. Summing the number of records incurring more than $k$ writes over all $k\ge 0$ yields the lower bound in \eqref{eq:binom}.

To show tightness, let $K$ be the least integer with $\binom{R+K}{R}-1\ge t$ (the case $t=0$ is trivial). Walking backwards from $(K,\dots,K)$, at each step replace the rightmost positive entry $p$ and its trailing zeros by entries $p-1$, producing the immediate lexicographic predecessor among nonincreasing vectors. In the forward direction from $(0,\dots,0)$, each step merges the corresponding suffix of tables with the new arrival into a fresh table while leaving the prefix untouched. In reverse, an entry of value $p$ experiences $K-p$ future merges, so that step's arrival incurs $K-p+1$ writes. For $1\le k\le K$, the steps with $p\ge K-k+1$ biject with nonzero nonincreasing vectors in $\{0,\dots,k\}^R$ by subtracting $K-k$ from positive entries, giving exactly $\binom{R+k}{R}-1$ such arrivals.

To truncate to $t$ steps, delete the excess arrivals with $K$ writes, prune them throughout, collapse intervening merges between consecutive retained arrivals into the next retained step, and drop trailing merges. No capacity constraint is violated, and every copied survivor in a collapsed step already paid at least one write there, so total writes do not exceed \eqref{eq:binom}. Equality follows from the lower bound.
\end{proof}

\begin{proof}[\cref{lem:entropy}]
Define the potential $\Phi=\sum_i s_i\log s_i$ over the tracked sizes $s_i$ of the tables, with $0\log 0=0$. If a step moves $m_i$ records from old table $i$ into fresh tables alongside the new arrival, set $m=1+\sum_i m_i$. Superadditivity of $s\log s$ implies that free remainders drop by at least $\sum_i m_i\log m_i$ relative to the old tables, while fresh tables contribute at most $m\log m$. Thus $\Delta\Phi\le m\,H(m_1/m,\dots,m_R/m,1/m)\le m\log(R+1)$. By convexity, the final potential is at least $t\log(t/R)$, and every arrival pays at least one write.
\end{proof}
\section{Small Binary Design Witnesses and Finite Checks}\label{app:witnesses}
As a finite-size sanity check on the bounded-degree linear system \eqref{eq:sparse}, \cref{tab:design} reports exact solutions over $\F$ when $\cU$ consists of all nonempty subsets of $[v]$ of size at most $k$ and $\cA$ consists of all subsets of size at most $T$. Each returned witness was independently re-expanded to verify $\Delta G=\lambda^{[v]}$ identically. An entry marked ``infeasible'' indicates that no design exists within the specified dictionary and table-degree cap $D_*$. In addition, the numerical cap and degree recurrences in \cref{lem:dict} hold for all $1\le J\le 256$ under both $(\alpha,\nu)=(24,17)$ and $(12,8)$, and an independent integer-partition dynamic program matches \eqref{eq:binom} on all $80$ pairs with $1\le R\le 5$ and $1\le t\le 16$ (giving $136,50,36,30,27$ writes at $t=16$, respectively).

\begin{table}[htb]
\centering\small
\caption{Exact solutions to the bounded-degree design system \eqref{eq:sparse} for small parameters. The last column counts nonzero terms in the returned witness without minimizing support size.}\label{tab:design}
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}rrrrrrr@{}}
\toprule
$v$ & $k$ & $T$ & $D_*$ & Columns & Rank & Witness terms \\
\midrule
3 & 1 & 1 & 1 & 12 & 6 & infeasible \\
3 & 1 & 1 & 2 & 24 & 18 & 3 \\
4 & 1 & 1 & 3 & 70 & 60 & infeasible \\
5 & 2 & 1 & 2 & 720 & 375 & 5 \\
6 & 1 & 3 & 4 & 2,352 & 1,492 & 15 \\
7 & 1 & 3 & 4 & 6,272 & 4,263 & 35 \\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Transcript and state checks.}
We enumerated all $4+27+16=47$ histories for $(n,\tau)=(2,2),(3,3),(4,2)$ in the two-permutation experiment. The exact joint opening distributions and conditional refresh laws agreed across histories at each size; reusing one dummy row distinguished histories. A cleartext recursive test matched a plain array on 74,016 accesses in 288 runs ($8\le N\le256$).

\paragraph{Communication counters.}
In \cref{tab:epoch}, the root allocates $2\tau$ rows per holder, each with one 64-bit timestamp and one 64-bit index plus a 128-bit pad per active scale. Plan is $8(2\tau)(1+3\lceil\log_{16}\tau\rceil)/N$ bytes per input word, not peak memory. We measure Init and subsequent traffic by summing sends over all three parties, checking against receipts. We exclude the test driver and socket framing. Refresh includes recursive reinitialization. The finite graphs use matching or complete lists; a publicly empty log skips lookup. Neither this sweep nor the single-lift control implements the asymptotic synthesis in \cref{sec:strong}.
\end{document}